\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[width=147mm,height=232mm,centering,headsep=6mm]{geometry}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\usepackage{bookmark}
\newtheorem{mainthm}{Theorem}

\newtheorem*{corollary}{Corollary}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\cO}{\mathcal O}
\newcommand{\cI}{\mathcal I}
\newcommand{\cF}{\mathcal F}
\newcommand{\cB}{\mathcal B}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Nef}{Nef}
\DeclareMathOperator{\mult}{mult}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\prr}{pr}
\title[The nef boundary and rational curves]{The nef boundary and rational curves\\
on Calabi--Yau threefolds}
\author{David Fernandez-Caballero}
\date{18 December 2026}

\begin{document}
\begin{abstract}
Let $X$ be a smooth connected projective complex threefold with numerically
trivial canonical class and nonzero real second Chern class. We prove
that if $\rho(X)\ge2$, then $X$ contains a rational curve and the
boundary of its nef cone contains a nonzero semiample class. This
reduces the existence problem for rational curves on simply connected
projective Calabi--Yau threefolds to Picard number one.
For $\rho(X)\ge2$, ampleness of every prime divisor would give
a sequence of ample classes $x$ of volume one for which both
$c_2(X)\cdot x$ and the infimum of $x^2\cdot S$ over all prime
divisors $S$ tend to infinity. By studying jets of symmetric
differentials along graphs of curves we show that the Seshadri
constants of such classes must tend to zero uniformly on $X$,
contradicting a lower bound obtained by moving multiplicities.
\end{abstract}
\maketitle

\section{Introduction}

Let $X$ be a smooth simply connected projective threefold over $\C$
with $K_X\simeq\cO_X$. One way to find a rational curve on $X$ is
to find a nonzero effective divisor on the boundary of its nef cone.
By log abundance a multiple of such a divisor defines a morphism
which contracts curves. Whether the morphism is birational or of
fibre type, its existence implies that $X$ contains a rational curve.

There are two difficulties with this approach. In Picard number two,
for instance, one has first to show that at least one of the two
boundary rays is rational. Even given an integral class on such a
ray, the usual vanishing argument for producing sections by
Riemann--Roch breaks down when the cube is zero. We shall use ample
classes approaching a boundary ray, without any rationality
assumption on the ray.

We work over $\C$, write $\equiv$ for numerical equivalence and put
$c_2(X)=c_2(T_X)$. A rational curve is an integral curve with
normalization $\PP^1$.

\begin{mainthm}\label{main}
Let $X$ be a smooth connected projective threefold with
\[
 K_X\equiv0,\qquad c_2(X)\ne0\ \text{in }H^4(X,\R),\qquad \rho(X)\ge2 .
\]
Then $X$ has a nonample prime divisor. Moreover, there is an effective
nef Cartier divisor $D\not\equiv0$ on $X$ which is not ample and for
which $|mD|$ is base point free for some $m>0$. The threefold $X$
contains a rational curve.
\end{mainthm}

The divisor $D$ need not be the prime divisor in the first assertion.
The theorem gives one semiample class on the punctured nef boundary
and makes no assertion about semiampleness of an arbitrary nef divisor.

\begin{corollary}
If a connected finite \'etale cover of a smooth projective threefold
$X$ satisfies the hypotheses of Theorem~\ref{main}, then $X$ contains
a rational curve. In particular, for smooth connected projective
threefolds with $K_X\simeq\cO_X$ and finite fundamental group the
existence problem reduces to simply connected threefolds of Picard
number one.
\end{corollary}

In the simply connected case with $K_X\simeq\cO_X$ we have
$H^2(X,\cO_X)=0$ by duality, so $\rho(X)=b_2(X)$.
Wilson \cite{Wil} proved the existence of rational curves for
$\rho(X)>19$. For $\rho(X)>13$ Heath-Brown and Wilson \cite{HW}
obtained a birational contraction with exceptional locus covered by
rational curves. Oguiso asked
whether a numerically nontrivial nef nonample line bundle suffices
for the existence of a rational curve \cite[p.~456]{Og}
(see also \cite[Conjecture~1.4]{LS}), and raised the existence
question in Picard number two \cite[Question~1.7(2) in the preprint]{Og2}.
Under the line bundle hypothesis, Diverio and Ferretti
\cite[Theorem~1.2]{DF} proved existence for $b_2(X)>4$, and
Liu and Svaldi \cite[Theorem~1.5]{LS} for $c_3(X)\ne0$ or
$b_2(X)\notin\{2,3,4\}$. In Theorem~\ref{main} we obtain the
boundary divisor without assuming a rational point on the punctured
boundary or imposing a condition on the Euler characteristic.

The main step is to find a nonample prime. Once one is known,
the cone and contraction theorems and threefold log
abundance give $D$. The implication from an effective nonample
divisor to a rational curve goes back to Peternell \cite{Pet}, with
the nonvanishing hypothesis on $c_2$ explicit in
\cite[Theorem~2.2]{DF}. We give the deduction in \S\ref{geometry}.
In the elliptic case we use the theorem of Diverio, Fontanari and
Martinelli \cite{DFM}, who extend a result of Oguiso \cite{Og}.

\medskip
For an ample real class $x$ of volume $x^3=1$ put
\[
 d(x)=\inf_{S\ \mathrm{prime}} x^2\cdot S,\qquad
 \eps(x;1)=\sup_{p\in X}\eps(x;p),
\]
where $S$ runs through the prime divisors and the supremum is the
Seshadri constant at a very general point. We adapt the proof of
Kai Xu's Chern degree estimate \cite[Theorem~3.1]{Xu}, keeping the
dependence on the Seshadri constant explicit. The resulting bound
requires no assumptions on the other birational models of $X$.

\begin{mainthm}\label{chern}
There are absolute constants $A,B>0$ with the following property.
On any smooth connected projective threefold with $K_X\equiv0$,
every ample real class $x$ with $x^3=1$ satisfies
\[
             \eps(x;1)d(x)\le A
       \qquad\text{or}\qquad
             \eps(x;1)^2\bigl(c_2(X)\cdot x\bigr)\le B .
\]
\end{mainthm}

To see how the estimate applies, suppose that on a threefold as in
Theorem~\ref{main} every prime divisor is ample. Then the nef and
pseudoeffective cones coincide, so the nef boundary lies on the cubic
$u^3=0$ (cf.~\cite[Proposition~2.1]{DF}). Fix an ample divisor $H_0$.
For a boundary point $u$ with $c_2(X)\cdot u>0$ consider
\[
                x_t=\frac{u+tH_0}{((u+tH_0)^3)^{1/3}}\qquad(t>0).
\]
As $t\downarrow0$, the Chern degree $c_2(X)\cdot x_t$ tends to
infinity, as does $x_t^2S$ for each fixed prime divisor $S$.
The difficulty is to make the latter assertion uniform in $S$.

Choose $u$ to maximize $c_2(X)\cdot v$ on the section $H_0^2v=1$
of the nef cone. The first nonzero term of $(u+tH_0)^2$ at $t=0$
is $u^2$ in numerical dimension two and $2tuH_0$ in numerical
dimension one. Its coefficient cuts out a face of the section
consisting entirely of maximizers. If $x_t^2S$ stayed bounded
along a sequence $t\downarrow0$ with $S$ varying, we would have
$H_0^2S\to\infty$ and $S/(H_0^2S)$ would approach this face.
But $S^3\le(x_t^2S)^3$, so Riemann--Roch and the elementary
estimate $h^0(X,S)\le S^3+3$ would bound $c_2(X)\cdot S$.
The normalized classes
could then accumulate only where the Chern degree vanishes.
Thus $d(x_t)$ tends to infinity. Moving multiplicities along curves gives
$\eps(x_t;1)\ge1/3$ once $d(x_t)\ge3$, contradicting Theorem~\ref{chern}.

Both this lower bound and Theorem~\ref{chern} are obtained by adapting
the arguments of Xu \cite[\S\S7.1--7.4]{Xu}. For $x$ on a rational ray,
jet separation at a point and passage to initial forms along the
diagonal supply sections of $\bigl(\Sym^n\Omega_X^1\bigr)(T)$ with
$T\equiv\beta n x$ and $\beta=O(1/\eps(x;1))$. To study these
sections along a map $g\colon C\to X$ from a smooth curve we use the
Harder--Narasimhan filtration of $g^*\Omega_X^1$. This filtration
lives on the graph of $g$. In passing to infinitesimal neighbourhoods,
any drop in weight under a change of adapted frames costs an increase
in the order of vanishing along the graph. If the least slope is
too negative, a fixed proportion of rows in the resulting matrix of
sections must vanish to order proportional to $n$.

In \cite[\S7.2]{Xu}, Xu combines two symmetric degrees by polarization
to obtain a generically spanning system and takes its determinant.
Here it suffices to find a single degree in which the generic rank
is close to full. Every maximal minor still uses many of the vanishing
rows. Thus for $s$ independent sections the multiplicity forced on
their wedge is of order $sn$, the same scale as its twist $sT$.
This exterior section is fixed before $g$ is chosen. Semistability
bounds the degree of any surface along which the section has such
high multiplicity. If $\eps(x;1)d(x)$ is
large, the exceptional locus thus has dimension at most one. On a
general surface $G$ we obtain a nef twist of the tautological class
on $\PP(\Omega_X^1|_G)$. Its fourth power gives the Chern bound.

\medskip
\noindent\textbf{Use of AI:} The proof and the entire text of this 
draft were generated primarily by GPT-6.3 Astra. The author claims 
no credit for the mathematical results.

\section{Polarizations of large surface degree}\label{growth}

Throughout the proof $X$ is a smooth connected projective threefold
with $K_X\equiv0$. We write line bundles additively.
By the Hodge index theorem, $c_1(X)=0$ in real cohomology and
$c_2(X)$ defines a linear form on $N^1(X)_\R$. We recall two consequences
of Yau's theorem \cite[Theorem~2]{Yau}. In any ample class the
Ricci-flat metric makes $\Omega=\Omega_X^1$ Hermitian--Einstein of
slope zero. The same holds for its symmetric and exterior powers and
their iterates, which are therefore slope semistable
\cite[Theorem~(2.4)]{Kob}. Moreover, for the Ricci-flat form $\omega$
and the curvature $\Theta$ of the tangent bundle,
\[
 c_2(X)\cdot[\omega]=
 \frac{1}{8\pi^2}\int_X |\Theta|^2\,d\mathrm{vol}_\omega .
\]
Indeed $\Theta$ is trace free and primitive, so that
$*\Theta=-\Theta\wedge\omega$ in the Chern--Weil formula, with
inner product $-\operatorname{tr}(UV)$ on skew-Hermitian matrices.
In particular $c_2(X)\cdot x>0$ for every ample class $x$ if
$c_2(X)\ne0$ over $\R$.

\begin{proposition}\label{escape}
Suppose $\rho(X)\ge2$, $c_2(X)\ne0$ over $\R$, and every prime
divisor is ample. There exist ample real classes $x$ with $x^3=1$
for which $d(x)$ and $c_2(X)\cdot x$ are simultaneously arbitrarily large.
\end{proposition}

\begin{proof}
We first record where integrality enters. For an ample Cartier divisor
$L$, Riemann--Roch and Kodaira vanishing give
\begin{equation}\label{RR}
 h^0(X,L)=\frac{L^3}{6}+\frac{c_2(X)\cdot L}{12},
\end{equation}
since $L-K_X$ is ample. The elementary degree bound
$h^0(X,L)\le L^3+3$ therefore gives
\begin{equation}\label{integral}
                    c_2(X)\cdot L\le 10L^3+36 .
\end{equation}
Indeed, if $h^0(X,L)\ge2$, resolve the linear system and write
$P=\mu^*L\sim M+F$ with $M$ the free moving part and $F$ effective.
For the image $Y$ of dimension $e$ we have
\[
 L^3\ge M^e P^{3-e}\ge\deg Y\ge h^0(X,L)-e .
\]
The first inequality uses nefness of $M$ and $P$. A general fibre has
a component meeting the isomorphism locus of $\mu$, hence of positive
integral $P$-degree, and the last inequality is the degree bound for a
nondegenerate projective variety.

Fix an ample Cartier divisor $H_0$ and consider
\[
             K=\{v\in\Nef(X)\mid H_0^2v=1\}.
\]
This section is compact, since $H_0^2$ is strictly positive on nonzero
nef classes by Hodge index. Every effective divisor is nef by
hypothesis and rational ample classes have effective multiples.
Thus $\Nef(X)$ is the pseudoeffective cone. A nef class of positive
cube is big and hence interior to this cone, so $v^3=0$
on the relative boundary of $K$.

For the moment let $u$ be any point of this boundary with
$c_2(X)\cdot u>0$. Set $a_t=u+tH_0$ and $x_t=a_t/(a_t^3)^{1/3}$.
As $t\downarrow0$, we have $c_2(X)\cdot x_t\to\infty$.
Let $\nu$ be the numerical dimension of $u$, so $\nu=2$ if $u^2H_0>0$
and $\nu=1$ otherwise. Put
\[
             \lambda(v)=u^\nu H_0^{2-\nu}v .
\]
The cube $a_t^3=3t u^2H_0+3t^2+t^3 H_0^3$ has order $3-\nu$ in $t$.
Since $a_t^2S\ge t^{2-\nu}\lambda(S)$ for every nef $S$, we obtain
for some $c>0$ and all small $t>0$
\begin{equation}\label{leading}
               x_t^2 S\ge c\,t^{-\nu/3}\lambda(S)
                    \qquad(S\ \text{prime}).
\end{equation}
Since $\lambda$ is nonnegative on the nef cone and $\lambda(H_0)>0$,
it is positive on the ample cone. Thus $x_t^2 S\to\infty$ for
each fixed prime divisor $S$.

Suppose the convergence is not uniform. There are $t_i\downarrow0$
and primes $S_i$ with $x_{t_i}^2S_i$ bounded. Only finitely many
numerical classes of primes have bounded $H_0^2$-degree, by compactness
of $K$ and discreteness of the numerical lattice. Hence $H_0^2S_i\to\infty$.
After passing to a subsequence we may suppose that $S_i/(H_0^2S_i)\to v\in K$.
By \eqref{leading}, $\lambda(S_i)\to0$, so $\lambda(v)=0$.
On the other hand, the Khovanskii--Teissier inequalities give
$S_i^3\le(x_{t_i}^2S_i)^3$. Thus \eqref{integral} bounds
$c_2(X)\cdot S_i$, whence $c_2(X)\cdot v=0$.

It suffices, then, to choose $u$ so that the Chern degree is positive
on the whole face cut out by $\lambda$. Take $u$ to maximize
$c_2(X)\cdot v$ on $K$. The maximum is positive and is attained
on the boundary even if the functional is constant, since
$\dim K=\rho(X)-1>0$. We claim that
\begin{equation}\label{face}
       v\in K,\quad \lambda(v)=0 \quad\Longrightarrow\quad
       c_2(X)\cdot v=c_2(X)\cdot u .
\end{equation}
For $\nu=1$ the form $(a,b)\mapsto H_0ab$ has signature
$(1,\rho(X)-1)$ and $u$ is isotropic. Its orthogonal space is
negative semidefinite with
radical $\R u$. Since $H_0v^2\ge0$, orthogonality gives $v=u$.

For $\nu=2$, the derivative of the cubic at $u$ is $3\lambda$.
Put $p=H_0/H_0^3$. For any direction $w$ with $H_0^2w=0$ and
$\lambda(w)>0$, the point $u+sw$ lies in $K$ for small $s>0$.
Indeed, as $w'$ runs along the segment from $p-u$ to $w$, the
cubes $(u+sw')^3$ are strictly positive for all sufficiently small
$s>0$, uniformly on the segment. The path starts in the interior
and cannot cross the boundary. Thus $c_2(X)\cdot w\le0$. For $v$ as
in \eqref{face}, take $w=u-v+\delta(p-u)$ and let $\delta$ decrease
to zero. This gives $c_2(X)\cdot u\le c_2(X)\cdot v$, proving
\eqref{face}. For the limiting class $v$ we now obtain
$0=c_2(X)\cdot v=c_2(X)\cdot u>0$, a contradiction.
\end{proof}

\section{Moving multiplicities}\label{moving}

We next need local positivity on the scale of the cube root of the
volume. For integral polarizations one can first bound the degrees
of covering curves and then apply Ein, K\"uchle and Lazarsfeld
\cite[Theorem~3.1]{EKL}. Keeping track of multiplicities at the
marked points in Xu's argument \cite[Lemma~7.1 and Proposition~7.2]{Xu}
gives the estimate directly. No assumption on $K_X$ is needed here.

\begin{proposition}\label{local}
Let $X$ be a smooth connected projective threefold on which every prime divisor
is ample. If $x$ is ample, $x^3=1$ and $d(x)\ge3$, then
$\eps(x;z)\ge1/3$ at a very general point $z\in X$.
\end{proposition}

\begin{proof}
We must exclude a family of numerically equivalent integral curves $C_t$
such that a general point $z$ lies on a member with
\begin{equation}\label{marked}
             \mult_z C_t\ge m,\qquad \frac{x C_t}{m}<\frac13
\end{equation}
for some positive integer $m$. We shall impose high multiplicity
on a section at a single point and propagate it along members of
the family. The loss in passing from a marked point to the whole
curve is governed by the ratio in \eqref{marked}. In at most two
such steps we shall force high multiplicity along a surface.

Stratify the integral curve loci in the Hilbert schemes into countably
many irreducible locally closed parameter spaces $T$, with their
reduced structure. The numerical class is constant on each stratum
by flatness, and each curve occurs just once. We may discard
families whose union is not dense, at the cost of a countable union
of proper closed subsets of $X$. For each remaining family we may
assume $T$ smooth and the normalization of the universal curve
equipped with maps
\[
           T\xleftarrow{\ p\ } P\xrightarrow{\ e\ } X
\]
such that $p$ is smooth and proper with connected fibres $F_t$,
$e|_{F_t}$ normalizes $C_t$, and $e$ is smooth at the generic point of
each $F_t$. Indeed, finite normalization commutes with passage to the
generic fibre, where it gives a smooth geometrically integral curve.
After shrinking $T$, smoothness and geometric integrality hold on all
fibres, and normalization is an isomorphism over the relative smooth
locus of the original family. The smooth locus of the dominant map
$e$ is dense and has open image under $p$. Restrict to that image
and repeat on the discarded parameter loci by Noetherian induction.

For $y\in F_t$ over $z$, let $a_y$ be the order of the ideal of $z$
on this branch. Then $\sum_{y\mapsto z}a_y=\mult_z C_t$, by taking
a general local hyperplane. This sum is also the length of the fibre
of the finite map $(p,e)$ at $(t,z)$. Consequently the marked
incidence in \eqref{marked} is closed in $T\times X$, by upper
semicontinuity for the finite direct image of $\cO_P$. Its image
in $X$ is constructible. This justifies the reduction to a single
family and a fixed $m$ by the curve formula for the Seshadri constant.

Normalization gives the following estimate. For every
member $C=C_t$, all $z,z'\in C$, and every nonzero section $s$
of a line bundle $L$ on $X$ we have
\begin{equation}\label{loss}
        \mult_{z'}s\ \ge\ \mult_C s\ \ge\
                     \mult_z s-\frac{LC}{\mult_z C}.
\end{equation}
Put $j=\mult_C s$, the order at the generic point. At a general point
of $F=F_t$ the differential of $e$ surjects on normal spaces, so the
first nonzero normal term of $s$ pulls back to a nonzero term of
order $j$. The lower terms vanish successively on all of $F$, since
the conormal powers are locally free there. As $F$ is a fibre of $p$,
the term of order $j$ belongs to
\[
  H^0(F,(e|_F)^*L)\otimes\Sym^j T_t^*T .
\]
Choose a nonzero component of this tensor, a section of degree $LC$.
In particular $LC\ge0$.

Suppose $M=\mult_zs>j$. At each $y$ over $z$ take local parameters
$(u,v)$ on $P$, where $v$ is a system of parameters from $T$ and
$u$ restricts to a parameter on $F$. Since the pullback of
$\mathfrak m_z$ modulo $(v)$ is $(u^{a_y})$, locally $e^*s$ belongs
to $((v),u^{a_y})^M$. Thus each coefficient of total $v$-degree $j$
in its power series has $u$-order at least $a_y(M-j)$. Summing
for the chosen component gives $LC\ge(M-j)\mult_z C$. This
argument requires no smoothness of $e$ over $z$. The first inequality
in \eqref{loss} follows by closedness of the point multiplicity loci.

Suppose now that \eqref{marked} holds over a nonempty open
$U\subset X$. Starting at a suitable point $z_0$, we can reach
infinitely many distinct whole members in at most two steps, where
a step along a curve must start at a point of multiplicity at least
$m$ on that curve. Indeed, if $m\ge2$, take a member marked at
$z_0\in U$. At each of its smooth points in $U$ a member marked there
must be different from the first. Infinitely many are needed, since
two distinct integral curves meet in finitely many points. The same
argument works for $m=1$ if at least two members pass through a
general point. In this case shrink $U$ so that this holds throughout
$U$, using constructibility of the incidence of pairs of distinct
members.

It remains to consider $m=1$ with a unique member through a general
point. Here we use ampleness of the prime divisors to find a special
point lying on infinitely many members.
In this case $T$ is a surface and the universal curve is birational over $X$,
by separability. Let $Z$ be its closure in
$\overline T\times X$, with $\overline T$ the projective Hilbert
closure of $T$. The proper birational map $Z\to X$ has connected fibres
since $X$ is normal. Fix $t\in T$. A general hyperplane section of
$\overline T$ missing $t$ contains an integral curve meeting $T$.
The closure of the union of the corresponding members is irreducible
of dimension at most two and contains infinitely many distinct
curves. It is therefore a prime surface. By ampleness it meets
$C_t$, say at $z_0$. By properness the fibre $Z_{z_0}$ meets the
hyperplane and also contains $t$. Connectedness implies that $t$
is not isolated in this fibre. Its open part in $T$ therefore gives
infinitely many members through $z_0$.
The point $z_0$ need not belong to $U$. Since $m=1$ and the
numerical class is fixed, every member through $z_0$ satisfies
\eqref{marked} there. Moreover, \eqref{loss} holds at every
point of each such member.

Choose a rational ample class $y$ sufficiently close to $x$ with
$y-x$ ample. Then $y^2S\ge x^2S\ge3$ for every prime $S$, and
by \eqref{marked} we can choose $\lambda$ with
\[
             2\,\frac{yC_t}{m}+\frac{y^3}{3}
                   <\lambda<(y^3)^{1/3}.
\]
Represent $y$ by a rational divisor. For $k$ sufficiently large and
divisible there is a nonzero $s\in H^0(X,ky)$ of order at least
$\lceil k\lambda\rceil$ at $z_0$, since
$\binom{\lceil k\lambda\rceil+2}{3}<h^0(X,ky)$.
On any member marked at $z_0$, \eqref{loss} gives
$\mult_zs\ge k\lambda-kyC_t/m$ at every point $z$. If $z$ is
marked on a second member, we may apply \eqref{loss} there with
this lower bound. Thus along each of the infinitely many curves
reached in one or two steps the order is at least
\[
               k\left(\lambda-2\,\frac{yC_t}{m}\right)>\frac{ky^3}{3}.
\]
The locus of order $>ky^3/3$ is closed and proper, so it contains
a prime surface $S$. At a general point of $S$ the point order
equals the divisorial order. This gives the contradiction
\[
        ky^3=y^2\operatorname{div}(s)
           \ge y^2S\cdot\mult_S s>3\cdot\frac{ky^3}{3} .\qedhere
\]
\end{proof}

Together, Propositions~\ref{escape} and~\ref{local} imply the first
assertion of Theorem~\ref{main} as soon as Theorem~\ref{chern}
is proved.

\section{Symmetric differentials from the diagonal}\label{diagonal}

We now drop the assumption on prime divisors. Fix an ample Cartier
divisor $H$ and put $r=(H^3)^{1/3}$, $x=H/r$. Write
$B_i=\Sym^i\Omega$ and $R_i=\rk B_i=\binom{i+2}{2}$.
For a vector bundle $B$ we use $B(T)$ for $B\otimes\cO_X(T)$.

\begin{proposition}\label{symbols}
For $0<\delta<1$ there is a constant $c_\delta$ depending only on
$\delta$ with the following property. Given $0<\eta<\eps(x;1)$, there
are an integer $n>0$, a Cartier divisor $T\equiv n\beta x$ with
$0<\beta\le c_\delta/\eta$, and sections
\[
             u_1,\ldots,u_s\in H^0(X,B_n(T))
\]
independent over $\C(X)$, with $s\ge(1-\delta)R_n$.
\end{proposition}

The point of using the diagonal is that imposing jets in one factor
gives a lower bound for the \emph{sum} of the dimensions of the
spaces of initial forms. To read this as a rank estimate, we need a
sharp upper bound per unit of generic rank, uniform in the symmetric
degree. We recall Xu's argument \cite[Lemma~7.3]{Xu}.

\begin{lemma}\label{rank}
For integers $i\ge0$, $t\ge1$, let $W\subset H^0(X,B_i(tH))$ have
generic evaluation rank $s$. Then
\[
           \dim W\le s\left(\frac{r^3t^3}{6}+O_{X,H}(t^2)\right),
\]
with the implied constant independent of $i$ and $W$.
\end{lemma}

\begin{proof}
By the Mehta--Ramanathan restriction theorem \cite[Theorem~6.1]{MR},
in the form given by \cite[Theorem~1.1]{Graf} with empty prescribed
set, fix a sufficiently divisible
$\kappa$ such that $\Omega$ is semistable on the smooth intersection $C$
of two general members of $|\kappa H|$. All $B_i|_C$ are then semistable
of slope zero.
Here and below we use semistability of tensor products on smooth
complex projective curves \cite[Theorem~3.18]{RR}. In characteristic
zero the symmetric powers are direct summands of the same slope
as the tensor powers.

Let $\cF$ be the saturation in $B_i$ of the image of
$W\otimes\cO_X(-tH)$. Both $\cF$ and $B_i/\cF$ are torsion free,
so both are locally free off a set of codimension at least two.
A general $C$ misses this set. Thus $\cF$ is a subbundle near $C$.
The curve $C$ may depend on $W$, while $\kappa$ depends only on $X$ and $H$.
Filter $W$ by the subspaces $W\cap H^0(X,\cI_C^j\cF(tH))$.
The filtration is separated by Krull intersection, and the conormal bundle
$\cO_C(-\kappa H)^{\oplus2}$ gives
\[
 \gr^j W\ \hookrightarrow\
 H^0\bigl(C,(\cF|_C)((t-j\kappa)H)\bigr)^{\oplus(j+1)} .
\]
The ambient bundle $(B_i|_C)((t-j\kappa)H)$ is semistable of slope
$D_j=(t-j\kappa)\kappa^2r^3$. For $D_j<0$ there is no section. Otherwise,
evaluation at $D_j+1$ distinct points is injective, since twisting
down by these points makes the ambient slope negative. Each copy
therefore contributes at most $s(D_j+1)$, regardless of the slopes
of $\cF|_C$. Summing gives the assertion, since
\[
 \sum_{j=0}^{\lfloor t/\kappa\rfloor}(j+1)\bigl((t-j\kappa)\kappa^2r^3+1\bigr)
          =\frac{r^3t^3}{6}+O_{X,H}(t^2).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{symbols}]
Take $p$ with $\eps(H;p)>\eta r$ and set $q=\lfloor\eta kr\rfloor$.
For $k$ large, $kH$ separates jets of order $q-1$ at $p$.
Indeed, on the blowup $\pi$ at $p$ with exceptional divisor $E$,
$k\pi^*H-(q+2)E$ is ample since $(q+2)/k<\eps(H;p)$. As
$K_{\widetilde X}\equiv2E$, Kodaira vanishing followed by the
Leray injection gives $H^1(X,\mathfrak m_p^q(kH))=0$.

Write $V_j=H^0(X,jH)$ and fix a positive integer $a$ to be chosen
in terms of $\delta$. Filter $V_{ak}\otimes V_k$ by
\[
 W_i=H^0\bigl(X\times X,\cI_\Delta^i\otimes
              (\cO_X(akH)\boxtimes\cO_X(kH))\bigr).
\]
Choose a subspace $U\subset V_k$ mapping isomorphically to the jets
at $p$. It does so on an open neighbourhood of $p$. Thus
\[
   (V_{ak}\otimes U)\cap W_q=0 .
\]
Indeed, on restriction to $\{z\}\times X$ for $z$ in this open,
an element of the intersection gives, up to a constant line factor,
a section in $U$ vanishing to order at least $q$ at $z$. It thus
vanishes on a dense open of the product.

The conormal bundle of the diagonal is $\Omega$. Hence
$W_i/W_{i+1}$ embeds in $H^0(X,B_i((a+1)kH))$ by taking the initial
form. Let $s_i$ be the generic rank of its image. With
$N=\dim U=\binom{q+2}{3}=\sum_{i<q} R_i$, Lemma~\ref{rank} gives
\[
 N\dim V_{ak}\le\sum_{i<q}\dim(W_i/W_{i+1})
   \le \left(\frac{r^3(a+1)^3k^3}{6}+O_{X,H,a}(k^2)\right)
                      \sum_{i<q}s_i .
\]
Using $\dim V_{ak}\sim r^3(ak)^3/6$ with $H$ and $a$ fixed gives
\[
 \limsup_{k\to\infty}\frac{1}{N}\sum_{i<q}(R_i-s_i)
              \le 1-\left(\frac a{a+1}\right)^3 .
\]
The indices $\eta kr/2\le i<q$ account asymptotically for $7/8$
of $N$. Choose $a$ so that the right hand side is less than
$7\delta/8$. For large $k$ some index $n$ in this interval satisfies
$s_n\ge(1-\delta)R_n$. Take $s=s_n$ independent sections from its
space of initial forms. Then $T=(a+1)kH$ and
$\beta=(a+1)kr/n\le 2(a+1)/\eta$, as desired.
\end{proof}

\section{Jets along graphs}\label{jets}

The sections just constructed may fail to be independent along
a curve. We need to measure how rapidly their wedge vanishes in
directions transverse to the curve. We recast the weighted vanishing
argument of Xu \cite[Lemma~7.4]{Xu} in terms of a single quotient
sheaf on a thickening of the graph.

Let $g\colon C\to X$ be a nonconstant morphism from a smooth connected
projective curve and set $E=g^*\Omega$. Suppose
\[
 b=-\mu_{\min}(E)>0 ,
\]
where $\mu_{\min}$ denotes the last Harder--Narasimhan slope. Let
$G_i$ be the graded bundles of the Harder--Narasimhan filtration,
of slopes $\lambda_i$ in decreasing order. Assign each member of
an adapted local frame the weight of its block. Counted with
multiplicity the three weights sum to zero, so they lie in $[-b,2b]$.

Give a symmetric monomial the sum of the weights of its factors.
Since adapted changes of frame on $C$ cannot decrease weights,
the monomials of weight at least $u$ span a subbundle
$F^{\ge u}\Sym^n E$. The rows of lower weight give coordinates on
the quotient $Q_{<u}=\Sym^n E/F^{\ge u}\Sym^n E$. At unchanged
total weight each factor must preserve weight. Thus the graded bundle of weight $w$
in $\Sym^n E$ is
\begin{equation}\label{grades}
 \bigoplus_{\substack{\sum m_i=n\\\sum m_i\lambda_i=w}}
                      \bigotimes_i\Sym^{m_i}G_i .
\end{equation}
It is semistable of slope $w$. In particular every graded slope of
$Q_{<u}$ is strictly less than $u$.

Write $I$ for the ideal of the graph $\Gamma\subset C\times X$.
As a section of the smooth first projection, $\Gamma$ is regularly
embedded with conormal bundle $E$, so $I^j/I^{j+1}=\Sym^j E$.
Lift the adapted frames locally to frames of $\prr_2^*\Omega$ near
$\Gamma$, and then take symmetric monomials. Such lifts exist by
lifting an invertible matrix modulo $I$ and shrinking. The lifted
frames need not respect any common filtration off $\Gamma$.

\begin{lemma}\label{weights}
Let $T$ be a Cartier divisor, $\ell=\deg g^*T$, and
$s\in H^0(X,B_n(T))$. In every frame as above, with any local
trivialization of the twist, the coefficient of $\prr_2^*s$ in
a row of weight $w$ belongs to $I^{j+1}$ whenever
\[
                         w+\ell+3bj<0,\qquad j\ge0 .
\]
\end{lemma}

\begin{proof}
The conormal factor $\Sym^j E$ has maximal slope at most $2bj$.
The larger allowance $3bj$ makes the cutoff independent of the lifts.
Indeed, a change of frame can lower the weight of a factor by as much
as $3b$, but every entry which lowers weight lies in $I$. We therefore
give each order of vanishing in $I$ weight $3b$.

In a lifted frame of $\cB=\prr_2^*(B_n(T))$ the terms of nonnegative
total weight, including the twist, form the subsheaf
\begin{equation}\label{weighted}
    \cF=\bigoplus_\alpha I^{k_\alpha}e^\alpha,\qquad
    k_\alpha=\min\{k\in\mathbb Z_{\ge0}\mid w_\alpha+\ell+3bk\ge0\},
\end{equation}
where $e^\alpha$ denotes the monomial of weight $w_\alpha$ times the
twisting generator. Consider the transition from a monomial of
weight $u$ with coefficient in $I^k$ to one of weight $w$. Each
term in the transition matrix is a product of $n$ frame entries
times a unit. If $v$ of these entries strictly lower weight, the
term sends the coefficient into $I^{k+v}$ and $w\ge u-3bv$. Thus
\[
                  w+\ell+3b(k+v)\ge u+\ell+3bk .
\]
Every term thus preserves the condition in \eqref{weighted},
including terms with $k=0$ and several weight decreases.
Applying this in both directions proves that $\cF$ is well defined
near the graph. Away from the graph we have $\cF=\cB$.

The quotient $\cQ=\cB/\cF$ is killed by a power of $I$. Its ordinary
$I$-adic filtration has graded sheaves on $C$ given by
\begin{equation}\label{jetgraded}
       I^j\cQ/I^{j+1}\cQ
        \simeq Q_{<-\ell-3bj}\otimes g^*\cO_X(T)\otimes\Sym^j E .
\end{equation}
Indeed, in \eqref{weighted} a row is killed by the natural map
\[
        \cB|_\Gamma\otimes (I^j/I^{j+1})
                         \longrightarrow I^j\cQ/I^{j+1}\cQ
\]
exactly when $k_\alpha\le j$, or equivalently
$w_\alpha\ge-\ell-3bj$. The kernel is therefore the corresponding
filtered subbundle tensored with the twist and $I^j/I^{j+1}$.
This identifies the quotient intrinsically at every order.

Using \eqref{grades} for the first and last factors of
\eqref{jetgraded}, we obtain a filtration with semistable pieces of
slopes strictly less than
\[
                       -\ell-3bj+\ell+2bj=-bj\le0 .
\]
Each graded sheaf therefore has no global sections. The finite
filtration gives $H^0(\cQ)=0$, so $\prr_2^*s$ belongs to $\cF$.
This is the asserted order bound.
\end{proof}

To pass from individual rows to the exterior power, we count how
many rows have high order even in the least favourable choice of
a maximal minor. Multiplicity of a vector bundle section at a point
means the minimum of the orders of its coordinates in a local frame.

\begin{proposition}\label{minors}
Let $n\ge1$ and let $u_1,\ldots,u_s$ be generically independent
sections of $B_n(T)$ with $R_n-s\le R_n/72$.
Set
\[
     \sigma=u_1\wedge\cdots\wedge u_s
       \in H^0\bigl(X,(\textstyle\bigwedge^s B_n)(sT)\bigr).
\]
If $b=-\mu_{\min}(g^*\Omega)>0$ and $\ell=\deg g^*T\le nb/4$, then
\[
                 \mult_{g(y)}\sigma\ge
             \left\lceil\frac{nR_n}{864}\right\rceil
                    \qquad\text{for all }y\in C .
\]
\end{proposition}

\begin{proof}
Choose one vector of weight $-b$ in a local adapted frame. Put
$h=\lfloor n/6\rfloor$. The monomials in which this vector occurs
at least $n-h$ times have weight at most $-nb+3bh\le-nb/2$.
There are $\binom{h+2}{2}\ge R_n/36$ of them, since
$6(h+i)\ge n+i$ for $i=1,2$. For every integer $0\le j<n/12$
we have $-nb/2+\ell+3bj<0$. Lemma~\ref{weights} puts every entry
of these rows in $I^{\lceil n/12\rceil}$.

The coordinates of $\prr_2^*\sigma$ are all the $s$-row minors.
Each omits at most $R_n/72$ rows and hence retains at least $R_n/72$
of the indicated rows. Every determinant product thus has order
at least $(R_n/72)(n/12)$ in $I$. Restriction to $\{y\}\times X$
sends $I$ to $\mathfrak m_{g(y)}$ and recovers $\sigma$. Neither
the graph construction nor this restriction requires $g$ to be
unramified or birational onto its image.
\end{proof}

\section{The Chern degree}\label{bound}

\begin{proof}[Proof of Theorem~\ref{chern}]
First let $x=H/r$ as in \S\ref{diagonal}. Fix $0<\eta<\eps(x;1)$
and take the sections of Proposition~\ref{symbols} with
$\delta=1/72$. Write $c=c_{1/72}$, so $T\equiv n\beta x$ with
$\eta\beta\le c$. Fix their nonzero wedge $\sigma$ and put
\[
       m_0=\left\lceil nR_n/864\right\rceil,\qquad
       V=\{z\in X\mid\mult_z\sigma\ge m_0\}.
\]
This is a proper closed subset, cut out by the jet of $\sigma$
of order $m_0-1$.

If $V$ contains a prime divisor $S$, let $a$ be the minimum
divisorial order of the coordinates of $\sigma$ along $S$.
At a general smooth point of $S$ some coordinate divided by the
$a$-th power of a local equation is a unit. Hence $a\ge m_0$.
Division gives an injection of sheaves
\[
             \cO_X(aS-sT)\ \hookrightarrow\
                      \textstyle\bigwedge^s B_n ,
\]
since the resulting section has no divisorial poles and $X$ is
normal. The target is semistable of slope zero with respect to $H$.
It follows that
\[
             a\,x^2S\le s\,x^2T=sn\beta ,
        \qquad d(x)\le 864\,\frac s{R_n}\,\beta\le864\beta .
\]
When $s=R_n$ the target is a line bundle and the same inequality
follows by effectivity.

Suppose instead that $\dim V\le1$. Choose a smooth general surface
$G\in|mH|$, $m\gg1$, containing no curve component of $V$.
Then for \emph{every} nonconstant morphism $g\colon C\to G$
from a smooth connected projective curve,
\begin{equation}\label{uniform}
               \mu_{\min}(g^*\Omega)\ge -4\beta\deg g^*x .
\end{equation}
Indeed, failure would give $b=-\mu_{\min}(g^*\Omega)>0$ and
$\deg g^*T=n\beta\deg g^*x<nb/4$. Proposition~\ref{minors} would
put $g(C)$ in the finite set $G\cap V$.

We can now apply the intersection argument of \cite[\S7.4]{Xu}.
Let $\pi\colon Z=\PP(\Omega|_G)\to G$ parametrize one-dimensional
quotients and let $\zeta=c_1(\cO_Z(1))$. Then
$\zeta+4\beta\pi^*(x|_G)$ is nef. Indeed, $\zeta$ is relatively
ample, and on the normalization of a horizontal curve the tautological
line is a quotient of $g^*\Omega$ for its map $g$ to $G$. Its degree
is at least the minimum slope in \eqref{uniform}. For $E=\Omega|_G$
the projective bundle formula gives
\[
  \pi_*\zeta^2=1,\qquad \pi_*\zeta^3=c_1(E)=0,\qquad
  \pi_*\zeta^4=c_1(E)^2-c_2(E)=-c_2(X)|_G
\]
in real cohomology. Consequently
\[
 0\le\int_Z(\zeta+4\beta\pi^*(x|_G))^4
   =-c_2(X)\cdot G+96\beta^2 x^2G
   =mr\bigl(96\beta^2-c_2(X)\cdot x\bigr).
\]
Thus $\eta d(x)\le864c$ or $\eta^2(c_2(X)\cdot x)\le96c^2$.
Letting $\eta$ increase to $\eps(x;1)$ proves the assertion on
rational rays.

Finally approximate any ample $x$ of volume one by rational $y$
with $y-x$ ample. For $x'=y/(y^3)^{1/3}$ we have
\[
    d(x')\ge\frac{d(x)}{(y^3)^{2/3}},\qquad
    \eps(x';1)\ge\frac{\eps(x;1)}{(y^3)^{1/3}} .
\]
Both follow by testing all surfaces or curves before rescaling.
Strict failure of both bounds at $x$ would therefore persist for
$x'$ sufficiently close to $x$.
\end{proof}

\section{The boundary divisor and the rational curve}\label{geometry}

The nonvanishing of $c_2$ matters even for the implication from a
nonample prime to a rational curve. The conditions $K_X\simeq\cO_X$
and $H^1(X,\cO_X)=0$ in \cite[Definition~(0.5) and Theorem~(1.1)]{Pet}
allow the Igusa example \cite[Example~2.17]{OS}. It is the quotient
of a product of three elliptic curves by a free action preserving the
product structure. Projection to the quotient of one factor gives a
morphism to a curve. A component of a fibre misses every other fibre
and is therefore a nonample prime divisor. Yet every map from
$\PP^1$ lifts to the product and is constant.

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
Suppose every prime on $X$ were ample. By Propositions~\ref{escape}
and~\ref{local} there would be ample classes $x$ of volume one
with $d(x)>\max\{3,3A\}$, $c_2(X)\cdot x>9B$ and $\eps(x;1)\ge1/3$,
contrary to Theorem~\ref{chern}. Fix a nonample prime $S$.

The Beauville--Bogomolov decomposition \cite[Theorem~2]{Beauville}
gives a finite \'etale cover with trivial canonical bundle. Taking
norms yields $K_X\sim_\Q0$.

For any effective Cartier divisor $F$, the pair $(X,\tau F)$ is
klt for sufficiently small rational $\tau>0$, as is seen on a log
resolution. If $F$ is nef, threefold log abundance
\cite[Theorem~1.1]{KMM}, with the correction \cite{KMMc}, makes
$K_X+\tau F\sim_\Q\tau F$ semiample. If $F$ is not nef, the cone
and contraction theorems \cite[Theorem~1.1]{Fujino} give an
$F$-negative extremal ray spanned by a rational curve and its
elementary contraction.

For $S$ nef we can thus take $D=S$. Otherwise every curve contracted
by the elementary contraction $X\to Y$ lies in $S$, since it has
negative $S$-degree. The contraction is consequently generically
finite, hence birational by connectedness of its fibres.
Pulling back a hyperplane section from a projective embedding of $Y$
gives a free nonample divisor $D$. In both cases $D$ is effective
with $H^2D>0$ for any ample $H$.

It remains to find a rational curve when $S$ is nef, since otherwise
the cone theorem has already supplied one. In dimension three the
decomposition above gives a cover which is a torus, a product of an
elliptic curve and a K3 surface, or a simply connected threefold
with trivial canonical bundle. A torus cover is excluded by
$c_2(X)\ne0$, since pullback is injective in real cohomology.
A projective K3 surface contains a rational curve by the
Bogomolov--Mumford theorem \cite[Theorem~2.4]{BT}. The image of
a rational curve under a finite morphism is again a rational curve,
since its normalization is dominated by $\PP^1$.

We may therefore pass to the simply connected cover, retaining the
notation $X,D$ for the cover and the pullback. Finite pullback
preserves semiampleness and detects ampleness and numerical
triviality. We now have $K_X\simeq\cO_X$. Suppose there is no
rational curve. Then every effective divisor is nef by the cone
theorem, hence semiample by the preceding argument.

Take the Stein factorization $f\colon X\to Y$ of the morphism given
by a free multiple of $D$. Thus $Y$ is normal projective and
$mD\sim f^*A$ for some $m>0$ and some ample Cartier divisor $A$.
The image has positive dimension, and $f$ cannot be finite.

If $\dim Y=3$, then $D$ is big. For $H$ ample, some $kmD-H$ has
an effective representative, as is also seen by twisting the
positive-rank sheaf $f_*\cO_X(-H)$ by $kA$ for large $k$.
This divisor is negative on any contracted curve, a contradiction.

If $\dim Y=2$, the general fibre is a smooth curve of genus one by
adjunction. Theorem~1.1 of Diverio, Fontanari and Martinelli
\cite{DFM} gives a rational curve on $X$. Indeed, the smooth
projective total space has finite fundamental group, the base is
projective, the general fibre has dimension one and
$K_X\simeq f^*\cO_Y$. This theorem allows singular bases and
requires no section of $f$.

Finally suppose $\dim Y=1$. A smooth general fibre $F$ has trivial
normal bundle and $K_F\simeq\cO_F$, so by the classification of
surfaces it is a K3 or an abelian surface.
The K3 case has already been excluded. For an abelian fibre we
reduce to the preceding case by a subtraction as in
\cite[proof of Theorem~1.6]{DFM}. With $H$ ample set
\[
             t=\frac{H^3}{3H^2F},\qquad L=H-tF .
\]
Since $F^2\equiv0$, we have $L^3=0$ and $L^2F=H^2F>0$.
For $m$ sufficiently divisible, subtract
$mt$ copies of the same fibre from $mH$. Each restriction to $F$
is $mH|_F$. By \eqref{RR}, Riemann--Roch and Kodaira vanishing on $F$,
\[
 \begin{aligned}
 h^0(X,mL)&\ge h^0(X,mH)-mt\,h^0(F,mH|_F)\\
   &= m^3\left(\frac{H^3}{6}-t\frac{H^2F}{2}\right)
                    +\frac m{12}\,c_2(X)\cdot H
     =\frac m{12}\,c_2(X)\cdot H>0 .
 \end{aligned}
\]
Thus $mL$ has an effective representative and is semiample.
Its square and cube show that the associated morphism has
two-dimensional image, which we have just ruled out.
\end{proof}

\begin{proof}[Proof of the corollary]
The first assertion follows by taking the finite image of the curve
upstairs. If $\pi_1(X)$ is finite and $K_X\simeq\cO_X$, the universal
cover is projective and its real second Chern class is nonzero.
Otherwise the curvature identity of \S\ref{growth} would make it
flat, impossible for a compact simply connected manifold of positive
dimension. Thus Picard number at least two on this cover suffices.
Conversely every map from $\PP^1$ lifts to the cover.
\end{proof}

\end{document}